\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,enumitem,array}
\hypersetup{hidelinks}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\title{Partial Boolean Algebras: Structure, Contextuality, Representation, and Open Problems}
\author{Joaquim Reizi Higuchi\\[3pt]\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026, v0.6.2; public release}
\begin{document}
\maketitle
\begin{abstract}
Partial Boolean algebras provide a precise logical framework for quantum events with locally defined Boolean operations. This survey systematically reviews their axioms, structure, maps, free presentations, representations, context reconstruction, decision problems, and connections to other quantum algebraic structures. Independent chapters discuss states, probability, measurement, composition, and applications to quantum information. We separate character existence from separation, preservation from reflection of compatibility, local state consistency from realizability, and exact from approximate operator models. We compare universal constructions with faithful representation requirements and distinguish established results from explicit residual problems. The survey incorporates derivations and technical explanations drawn from a targeted primary-text corpus, along with scope-limited recent work on dimension and context-deletion costs.
\end{abstract}
\tableofcontents
\clearpage
\section{Introduction, scope and historical questions}
Quantum event structures retain Boolean reasoning locally while refusing to assign a meaning to every conjunction. This is neither a cosmetic change of notation nor merely an alternative presentation of the lattice of closed subspaces. In a partial Boolean algebra (PBA) the domain of an operation is part of its structure: knowing that two propositions are incompatible is different from knowing that their meet is zero. Two research programmes follow. The first reconstructs event algebras from overlapping Boolean pieces, including their possible enlargements. The second asks whether local probabilities or values can be combined globally. Neither solves the other automatically.

The foundational work of Kochen and Specker \cite{KS} concerns a partial algebra of commuting projections and the absence of a global nondegenerate Boolean representation. The precise categorical formulation was developed in Bell's reflections \cite{PBA-Bell}, which distinguish a Boolean approximation, ordinary embedding and injectivity merely on compatible pairs. More recently the context diagrams of van den Berg and Heunen \cite{PBA-VH}, and the free compatibility extension of Abramsky and Barbosa \cite{PBA-AB}, implement the local-to-global idea with universal properties. Concurrent developments reconstruct sharp event systems from atom graphs, give operational and sheaf-theoretic notions of contextuality, and derive exact computational boundaries. Each uses a different signature and requires a distinct statement of faithfulness.

The central questions of this article are: which information is preserved by forgetting total lattice operations, what is recovered from local Boolean data, what can be added without conflation of labels, and what changes when deterministic values are replaced by probability, sharp operators or general effects? In particular, equality reflection, order reflection, compatibility reflection and probability reproduction are kept separate. We review theorems with their actual hypotheses and selected proof mechanisms; a negative theorem in a related signature is not called a solution to a stronger problem. Where an extension problem remains unresolved, we specify a proof obligation rather than a percentage or analogy.

The primary corpus examined consists of specialist papers in PBA structure, quantum contextuality, finite representations and their explicit interfaces with orthomodular structures, operator algebras and measurement theory. Targeted exact theorem and proof passages were checked using full texts; this is not a claim of an independent proof audit of every cited paper. Earlier Higuchi research is cited in third person; unpublished internally audited work is distinguished from public sources. Source identifiers are retained to assess provenance. This manuscript and its accompanying supplementary materials have been approved by the author for public distribution under CC BY 4.0.

\begin{table}[htbp]
\centering\small
\caption{Fifteen algebraic research questions and independent operational topics in this survey.}
\begin{tabular}{p{.43\linewidth}p{.47\linewidth}}
\hline
Core question & Distinguished treatment\\\hline
Axioms, independence and degenerate objects & Definition, local Boolean closure, LEP\\
Models and countermodels & Horizontal union, nondegenerate reflection, projections\\
Subobjects and embeddings & Weak, injective, compatibility-reflecting\\
Morphisms, congruences and quotients & Definedness, diagram quotient and reflection\\
Free objects, generators and presentations & Universal partial algebra and forced pairs\\
Products, coproducts and pasting & Context diagrams, free enlargement, tensor\\
Center and decomposition & Global compatibility and complemented splitting\\
Representation & Context, Boolean and Hilbert/effect models\\
Equational and conditional theory & Meaningful terms and definedness premises\\
Classification & Atom graphs and finite incidence constraints\\
Finiteness and completion & Compactness, complete contexts and limits\\
Decision and complexity & SAT, real algebraic feasibility, unbounded dimension\\
Duality and categories & Stone reflection, presheaves, graph reconstruction\\
Relations to other algebras & OML, OA, EA, C* and Jordan boundaries\\
Open problems & Precise surviving questions and proof tests\\\hline
Five independent operational chapters & States; probability; measurement; composition; quantum information\\\hline
\end{tabular}
\end{table}

\section{Axioms, independence and the domain of a term}\label{sec:axioms}
\begin{definition}
A PBA is a set $A$ with constants $0,1$, total complement $a\mapsto a'$, a symmetric reflexive relation $\sim$, and binary operations $\wedge,\vee$ whose domain is precisely $\sim$. Every pairwise compatible subset lies in a Boolean subalgebra, including the given constants, and all operations on that Boolean algebra agree with the partial structure. We allow the singleton object for categorical constructions; when considering a nondegenerate model we require $0\ne1$. A homomorphism maps constants, complement and compatible pairs and their Boolean operations to corresponding data.
\end{definition}
The convention here is the strong Kochen--Specker convention used in \cite{PBA-AB,PBA-VH,PBA-DawarShah}. Bell \cite{PBA-Bell} explicitly works with the weaker axiom that each compatible pair generates a Boolean subalgebra and excludes singleton objects. Budroni and Morchio \cite{PBA-BudMor} take a family of overlapping Boolean algebras, with intersections subalgebras and coinciding partial operations, separately imposing the stronger joint-context axiom where needed. One cannot automatically identify these conventions: that binary operators exist on every compatible pair does not, without further constraints, force an arbitrary pairwise compatible set into one common algebra. A finite family of joint measurement subsets not closed under taking all cliques also fails that axiom if edges alone are used to define compatibility. We return to this distinction for POVMs.

Logical operations involving incompatible events are undefined even in a projection PBA in which underlying lattice meet and join happen to exist. A term $t$ formed from constants, complement, meet and join is meaningful for an assignment if its subterms are meaningful and if both operands at each binary node are compatible. Meaningfulness of the leaves is insufficient. Thus the conditions
\[
\text{$t,u$ are meaningful and } t=u,\qquad
\text{whenever $t,u$ are meaningful, } t=u
\]
are different statements about assignments. Another difference is between undefinedness and being meaningful with value zero.

The relation $a\le b$ means $a\sim b$ and $a\wedge b=a$. Orthogonality in a Boolean context means $a\wedge b=0$, equivalently $a\le b'$. An alternative notion of exclusivity requires a witness $c$ with $a\le c$ and $b\le c'$. The latter need not imply compatibility in an arbitrary PBA. The logical exclusivity principle (LEP) requires precisely that implication. Proposition 22 of \cite{PBA-AB} identifies LEP with transitivity of the PBA order. This is structural: it does not depend on a probability distribution. An axiomatic independence claim requires models witnessing failure of each targeted axiom while preserving all the other listed axioms; we do not infer a minimal independent axiom list from a definition.

\begin{proposition}
In an exclusive PBA, if $a\le b$ and $b\le c$, then $a\le c$. Conversely, if $\le$ is transitive, then exclusivity entails compatibility.
\end{proposition}
\begin{proof}
If $a\le b$ and $b\le c$ then $c'\le b'$, by the Boolean calculation in the context containing $b,c$. Thus $a,c'$ are exclusive with witness $b$ and hence compatible. Complements then give $a\sim c$. Now $a,b,c$ are pairwise compatible; within their common Boolean algebra $a\le c$. Conversely, if $a\le d$ and $b\le d'$, then $d\le b'$ by complementation in the second context. Transitivity yields $a\le b'$, which by definition implies compatibility.
\end{proof}
This proof makes explicit where the strong common-context axiom is used. It is the argument behind the criterion of \cite{PBA-AB}.

\section{Canonical examples, separation and counterexamples}
A Boolean algebra is a PBA where all pairs are compatible. Another family is the horizontal union of nontrivial Boolean algebras with their $0,1$ identified; different blocks have no further compatibility. A pairwise compatible set containing a nonconstant element lies within one block. This model shows that compatibility is not generally transitive: a constant mediates compatibility between otherwise incompatible elements.

Let $M$ consist of $0,1,x,x',y,y'$; its blocks are the four-element algebras on $x$ and $y$. Binary characters independently choose a bit on each generator, so the map
\[
x\longmapsto \{(1,0),(1,1)\},\quad
y\longmapsto \{(0,1),(1,1)\}
\]
into $\mathcal P(\{0,1\}^2)$ is an injective morphism but not compatibility-reflecting. A total Boolean target contains every pair as a compatible pair. This is the elementary instance of Bell's paired involution example \cite[p.~231]{PBA-Bell}. Embedding into a Boolean algebra under the historical injective-morphism convention is weaker than induced partial-subalgebra embedding. A non-Boolean PBA cannot embed in a Boolean algebra with exact reflection of compatibility.

The partial algebra of projectors on a Hilbert space has $p\sim q$ if $pq=qp$. In a joint commuting context the meet and join are $pq$ and $p+q-pq$, respectively. For rank-one projections onto distinct rays, compatibility is equivalent to orthogonality; for higher ranks compatibility and orthogonality are different. A finite set of projections usually is not closed under the partial operations, so a finite list of projective measurements and its generated PBA must be distinguished. Even if the list is finite the algebra generated by repeatedly applying compatible operations need not be finite.

\begin{table}[htbp]\centering\small
\caption{Model classes and their failure of converses.}\label{tab:models}
\begin{tabular}{p{.26\linewidth}p{.31\linewidth}p{.34\linewidth}}\hline
Model & Retains & Not inferred\\\hline
Boolean algebra & All logical operations & Nontrivial incompatibility\\
Horizontal union & Local Boolean logic, independent choices & Reflection into total target\\
Projection PBA & Joint commutative projection contexts & All noncommuting lattice meets\\
POVM event system & Positive effects and measurement normalizations & PBA clique axiom\\
Hypergraph of contexts & Listed normalized probabilities & Equality of generated Boolean events\\
Internal spectral locale & Context-indexed commutative information & Global two-valued point\\\hline
\end{tabular}\end{table}

The first sharp structural obstruction is the classical KS theorem \cite{KS}. In contrast the existence of nonclassical PBA structure is not equivalent to the KS property. The horizontal union above is non-Boolean but admits separating characters. Conversely, in the full projection PBA for a Hilbert space of dimension at least three, no character exists; the standard normalized probability states remain. This separates logical inconsistency of global classical values from inconsistency of the empirical model.

\section{Subobjects, maps and Boolean approximation}
A subset of a PBA is an induced subalgebra when it contains constants, complements, and values of every compatible pair in the subset and when its compatibility relation is inherited. An injective morphism need not have induced image. An embedding without adjective means an injective PBA homomorphism; an induced embedding additionally reflects compatibility. A weak embedding in Bell's historical notation is injective on any compatible pair, not necessarily on all labels. In an OMP paper, weak often means preservation of designated orthogonal sums without order reflection; the conventions must not be identified.

\begin{proposition}[Boolean approximation, after Bell]\label{prop:reflection}
Assuming the Boolean prime ideal principle, for a nondegenerate PBA:
\begin{enumerate}[label=(\roman*)]
\item There is a universal Boolean algebra $B(A)$ with map $i:A\to B(A)$, allowing $B(A)$ to be trivial.
\item $B(A)$ is nontrivial if and only if $A$ has a character $A\to2$.
\item $i$ is injective iff characters separate all pairs of distinct elements; it is injective on compatible pairs iff corresponding restricted separation holds.
\end{enumerate}
\end{proposition}
\begin{proof}
In the full Boolean algebra freely generated by symbols $p_a$, impose $p_0=0$, $p_1=1$, $p_{a'}=p_a'$ and $p_{a\vee b}=p_a\vee p_b$ for all compatible $a,b$. The quotient by the Boolean congruence generated by these equations is $B(A)$, and the universal property follows from freeness followed by quotienting. A homomorphism $B(A)\to 2$ exists for a nontrivial Boolean algebra; by universality these are exactly the characters of $A$. Characters of a Boolean algebra separate distinct elements by the ideal principle, so equality of $i(a),i(b)$ is equivalent to agreement of all characters on $a,b$. Restricting to either all pairs or compatible pairs proves the assertions.
\end{proof}
This is a modern singleton-allowing formulation of Bell's original Theorems 1--2 \cite{PBA-Bell}, complemented by the Stone reflection of \cite{PBA-VH}. It requires no Hilbert-space coordinates. Classical nontriviality and injectivity of the unit are different, as are injectivity and compatibility reflection.

If $A$ has no character, the propositional diagram in the proof is inconsistent. By compactness a finite set of diagram formulas is inconsistent, hence a finitely generated sub-PBA of $A$ is already uncolourable. This is Bell's corollary at p.~230. It does not say the sub-PBA is a finite set. In a finite explicit table, all characters can be found by truth-value constraints. For a finite presentation whose generated PBA may be infinite, the additional issue is complete derivability of meaningful terms.

\section{Quotients, kernels and congruence data}
The kernel equivalence $a\equiv_h b$ of a PBA morphism $h$ identifies equal labels. It does not by itself encode all newly compatible pairs in the image. Take $M$ above and its injective morphism into the 16-element Boolean algebra. Its kernel is equality, but the target operations include mixed unions and intersections absent from $M$. Quotienting a total algebra by a congruence preserves totality of the operation; in a partial algebra the domain is an additional relation whose enlargement is significant.

The category of PBAs is complete and cocomplete in the convention allowing degenerate algebras \cite{PBA-VH}. A coequalizer identifies selected pairs via the corresponding universal construction; it can also create new compatibility and values. Abstractly the universal quotient $q$ satisfies $qf=qg$ and every such cocone factors through it. Concrete term construction must ensure that the quotient relation on symbols is closed under every axiom needed to make newly compatible sets Boolean. A finite label equivalence tested only on old compatible pairs is not a replacement for this closure.

The distinction from orthomodular-poset quotients is illustrated by Pták and Wright \cite[Thms.~2.2--2.4]{PBA-ConcreteQuot}: a quantum logic is a strong homomorphic image of a concrete logic in their specific surjective morphism category, and very strong quotients preserve concreteness. Their construction uses pasted Boolean blocks and refinements, not a classical global valuation of the target. Thus the algebraic conclusion does not imply that every source is faithfully embedded in a set representation, and the word strong in that paper should be read with its morphism definition.

A compatible family of Boolean quotient maps on a context diagram yields a PBA cocone, with a universal colimit. If a subset of labels must survive, the condition is that each pair has some admissible separating model. This follows tautologically from universality; the research problem is to construct the models or a terminating normal form.

\subsection{Comparing quotient mechanisms}
In the quotient described by Pták--Wright the original and target logics retain their designated orthosums; a surjective morphism can identify separate blocks without preserving the source's concrete valuation semantics. By contrast the partial-Boolean coequalizer closes the entire resulting compatibility relation under the clique axiom. For a fixed equivalence $\theta$ on labels the quotient relation obtained by declaring $[a]\sim[b]$ if some representatives are compatible is not automatically a PBA compatibility relation with well-defined operations: two different pairs of representatives may produce inequivalent meets, and a newly compatible clique may require additional Boolean terms. A congruence test must establish both compatibility of results and existence of the new Boolean contexts. This explains why ordinary quotienting in the Boolean variety followed by forgetting structure computes the Boolean reflection rather than the partial-Boolean quotient. A separating model argument is useful only if it preserves the added relations in the partial signature; a classical evaluation sees precisely the Boolean quotient.

\section{Free partial algebras, generators and presentations}
The free extension of compatibility developed by Abramsky and Barbosa \cite[Thm.~1]{PBA-AB} provides the exact answer to adding new defined operations. For a PBA $A$ and relation $R\subseteq A^2$, there is a morphism $\eta_R:A\to A[R]$ sending pairs in $R$ to compatible pairs, universal with that property. The construction uses formal terms together with derivation rules for meaningfulness, equality and compatibility. Such rules are interdependent: forcing compatibility between two old generators makes their meet meaningful, and equal terms may force additional compatibilities and operations. Rather than close an equivalence alone, they close a simultaneous three-sorted derivation relation.

\begin{proposition}
Every character of $A$ has a unique extension to $A[R]$. If characters separate $A$, then $\eta_R$ is injective for any $R$.
\end{proposition}
\begin{proof}
The target $2$ has total compatibility, so every old character belongs to the class of morphisms to which the universal property applies. If $\eta_R(a)=\eta_R(b)$ their values under all extensions agree, hence all old characters agree and separation implies $a=b$.
\end{proof}
This elementary consequence already resolves faithful enlargement for one class; a new unconditional proof needs a different witness mechanism. In particular, a PBA with no characters fails the hypothesis, while an injective morphism into a non-Boolean target may still exist.

The free PBA on a set of entirely unconstrained generators is the coproduct of their four-element Boolean algebras, where each one-generator map chooses an arbitrary target event. Additional compatibility can be imposed by $R$; a local equation by a coequalizer imposing equality on meaningful terms. The fully compatible case recovers the free Boolean algebra. The exact equivalence problem for a generated universal object is distinct from evaluating a term against a finite supplied table.

A finite presentation with local Boolean generators and identifications may be viewed as a context diagram. Three operations are distinct: (i) imposing identities of old event labels; (ii) forcing additional compatible pairs; (iii) adding new contexts. In all cases one obtains a universal model, possibly degenerate; the main model-theoretic question is faithful survival of existing labels. A proof of existence from a categorical limit theorem is only the first stage. Future algorithmic work must either bound derivation depth for forced equalities or construct faithful separating models for nonidentifications.

\section{Products, coproducts and pasting of contexts}
Products of PBAs are formed on Cartesian products, with coordinatewise compatibility and operations. A subset of pairwise compatible tuples projects to compatible sets in every coordinate; choosing Boolean subalgebras containing those sets gives a product Boolean context. The projections and pairing maps preserve the partial structure. A horizontal union is a different construction. The coproduct of a family of PBAs is obtained by taking the disjoint union and identifying only their constants (for nondegenerate factors). Mixed nonconstant pairs from distinct factors are not compatible. Each compatible set is contained in one factor together with the constants. These constructions explain why an ordinary product should never be called a quantum tensor without specifying a universal pairing or physically relevant composite.

Let $\mathcal B(A)$ denote the poset of Boolean subalgebras. Van den Berg and Heunen \cite[Thm.~4]{PBA-VH} proved that $A$ is the colimit of its finitely generated Boolean subalgebras in the partial-Boolean category. To see this, every element lies in its single-generated algebra, and a compatible pair lies in a finitely generated context. A compatible family of Boolean morphisms to an arbitrary PBA agrees on the single-generator subalgebras and therefore defines a function on $A$. Within each two-generator context it respects the defined operations, so it is a PBA morphism; its uniqueness follows because every element occurs in the diagram. This argument avoids adding new relations and is different from taking the colimit in Boolean algebras. The latter is $B(A)$, whose unit can identify labels or collapse to the singleton.

An arbitrary diagram of Boolean algebras with intersections must still be checked against the PBA clique axiom. Pasting listed blocks is not just gluing underlying sets: existing intersections may introduce compatible families not contained in a declared context. One safe sufficient condition is that the pasted family actually exhaust all pairwise compatible sets, with agreement on overlaps. Pasting may be analyzed by a universal colimit, but that construction may not be the intended finite set. The original labelled diagram must be shown to survive injectively.

For orthomodular systems, partition logics \cite[Thm.~6.2]{PBA-Partition} provide a closely related representation by partitions whose blocks are Boolean. The separating prime ideal construction realizes event labels by subsets of the prime-ideal space. Two events can be test-compatible even if they are also subsets in a common powerset model; carrying only the subsets and discarding allowed test partitions loses the partial relation. In particular, a partition representation is not automatically an induced embedding into the full powerset PBA.

Acyclic diagrams give an important sharp gluing case, treated in the probability chapter. For more general diagrams, wholesale importation of free products from universal algebra misses the partial-operation relation. Any proposed amalgamation theorem must state whether the factors are merely injected, their original compatible pairs and noncompatible pairs are reflected, or the resulting universal object preserves all their state families. Counterexamples to one condition do not automatically disprove the others.

\subsection{Free pasting versus coherent gluing}
A coproduct and an amalgam  have different data. In the coproduct of two nondegenerate PBAs every nonconstant compatible pair stays in one summand, so old labels survive without cross-context requirements. For a pushout over a shared Boolean algebra $C$, one instead identifies the two copies of all labels of $C$. An equality such as $a\wedge c=b$ from one chart can create a new compatible clique with events of the other chart once other cross-compatibilities are forced; the universal partial-Boolean construction has to close these new operations and cannot be treated as an unqualified disjoint union. The colimit theorem of van den Berg--Heunen constructs $A$ from the \emph{actual} context diagram of an existing PBA, where every required clique already has a carrier. Abramsky--Barbosa's free compatibility construction imposes additional relations on a supplied PBA, where the same clique condition can generate new terms. The former recovers old terms; the latter may introduce or identify them. This distinction is central to RP2 rather than a categorical reformulation of the same theorem.

\section{Central elements and decomposition}
The natural notion of a central element $c$ in a PBA is that $c\sim a$ for every $a$. In any PBA this set $Z(A)$ is a Boolean subalgebra. Indeed, if $c,d$ are central and $a$ is arbitrary, then $a,c,d$ belong to a common Boolean subalgebra. Therefore $a$ is compatible with $c\wedge d$, $c\vee d$ and $c'$; closure follows. The central elements are mutually compatible, so the inherited operations on the set determine a Boolean algebra.

In the exclusive case (equivalently, the PBA order is transitive), a complemented splitting follows from LEP itself. Given central $c$, define relative contexts in the intervals $A_c=[0,c]$ and $A_{c'}=[0,c']$, with $c$ and $c'$ as relative units. For $u\le c$ the relative complement is $c\wedge u^{\prime}$ (and for $v\le c^{\prime}$ it is $c^{\prime}\wedge v^{\prime}$), using the ambient Boolean complement. For each $a$, the decomposition $a=(a\wedge c)\vee(a\wedge c')$ is computed in a context containing $a,c$. The cross components are exclusive by witness $c$, hence compatible by LEP. Define $\Phi(a)=(a\wedge c,a\wedge c')$, and $\Psi(u,v)=u\vee v$ for $u\le c$, $v\le c'$. Since $u,v,c$ are pairwise compatible, the Boolean calculation gives $\Phi\Psi(u,v)=(u,v)$ and $\Psi\Phi(a)=a$. Both maps preserve compatible pairs and operations: for $a\sim b$, use the context containing $a,b,c$; conversely for $u\sim\widetilde u$ in one interval and $v\sim\widetilde v$ in the other, all cross pairs are exclusive and compatible, so use the common context of four components and $c$.
Thus in the exclusive strong-PBA convention, the expected factorization $A\cong A_c\times A_{c'}$ holds. Here each relative interval is itself a PBA: complements are $c\wedge u'$ and the unit is $c$, and compatible subsets can be extended by the central $c$ before restricting the Boolean context. Notice the necessity of the step guaranteeing mixed components are compatible. Without LEP, one cannot invoke transitivity of the partial order or the definition of exclusivity as a joint-context guarantee.

This splitting differs from a decomposition into maximal Boolean blocks. A maximal Boolean subalgebra need not be a direct factor; blocks can have noncentral intersections. A central decomposition is reversible and makes products of states and labels transparent; a context cover is merely a local description. For OMLs, strengthened measure conditions distinguish genuine Boolean algebras: Pták and Pulmannová \cite[Thm.~1]{PBA-BooleanChar} characterize Boolean OMLs using a designated relatively additive state condition; ordinary characters alone do not suffice. Tkadlec \cite[Thms.~2.6,3.6]{PBA-BooleanOMP} relates a specific zero-meet orthogonality property of orthoposets to full two-valued states, and obtains a Boolean lattice under orthocompleteness. Those statements impose stronger host-order axioms than local Booleanity.

\subsection{Central factors and global characters}
The complemented decomposition from LEP gives a precise direct product property for characters. Let $h:A\to2$ be a character and let $c$ be central. If $h(c)=1$ then $h(c^\perp)=0$, so for all $a$ the component $a\wedge c^\perp$ maps to zero; restriction to $A_c$ determines $h$. If $h(c)=0$ the other factor determines it. Conversely any character of a nontrivial factor composes with the product projection to one of $A$. Hence the set of characters decomposes as the disjoint union of factor character sets. This applies with the relative units and operations described above, and does not assert that a factor with no characters has a Boolean representation. A separating family on the product must separate labels differing in each nontrivial factor, so the product is character-separated exactly when all nontrivial factors are. The same restriction argument for a normalized state $s$ gives convex decomposition along the central partition: if $t=s(c)\in(0,1)$, divide the restrictions by $t$ and $1-t$, respectively. The endpoints omit a zero-weight restriction. This supplies an exact state construction from an algebraic central split rather than assuming arbitrary context overlaps are central.

\section{Representation: context, Boolean, graph and operator data}
The universal Boolean approximation of Proposition \ref{prop:reflection} characterizes classical embeddability. The context representation $A=\mathrm{colim}\mathcal B(A)$ characterizes a different kind of local representation. An operator representation is a map from the partial algebra into the commuting projection event algebra of some Hilbert space. Faithful operator representation requires exactly the desired reflection: injectivity, preservation of all old operations, and (if demanded) reflection of $\sim$. It is not sufficient to assign projections only to atoms of designated blocks without checking that different expressions denoting a common event agree. In a generated algebra one must prove that all new defined terms and identifications follow the presentation.

For sharp projective measurement graphs, Heunen and co-authors \cite[Thms.~1--4]{PBA-HeunenGraph} realize any graph as the commutation graph of projections and show there is no uniform dimension in which all finite graphs are realized. The construction uses rank-one rays with a prescribed zero pattern of inner products, which gives commutation for distinct rays exactly on edges. A way to see the basic existence statement is to choose a positive definite Gram matrix $G=I+\varepsilon A_{\overline{\Gamma}}$ where $\Gamma$ is the desired orthogonality graph and $\varepsilon>0$ is sufficiently small that $\varepsilon\|A_{\overline{\Gamma}}\|<1$. The vectors forming a Gram factorization are linearly independent; their nonzero orthogonality pattern realizes $\Gamma$. Their projection commutation graph is the same, since distinct independent rank-one projections commute exactly when orthogonal. This bound depends on the number of vertices and does not force equalities among joins of different sets of rays.

Harding and Salinas Schmeis \cite[Thms.~3.1,3.3, Cor.~3.8]{PBA-HGraph} prove induced orthogonality-graph representation in finite-dimensional real space, finite OML atom graphs, and arbitrary graphs in atomic OMLs via compactness. The finite-OML construction adds Boolean tagging and atom/coatom data. These results explain why a bare compatibility or orthogonality graph cannot distinguish all PBA structures. In addition, the same paper gives a complex three-dimensional Greechie pattern that cannot be realized in real three-dimensional geometry; allowing dimension or field to vary changes the feasibility question.

For OML and operator-algebra structure, Harding and Lindenhovius \cite[Thms.~3.16,3.36]{PBA-OrthoGeom} recover normal Jordan homomorphisms from appropriate complete projection maps of AW*-algebras, with exclusions of type-$I_2$ domain components as stated in their theorem. This gives a bridge from sufficiently complete projection structure to Jordan operations, not an extension theorem for every map of finite PBA label diagrams. One must verify preservation of complete lattice structure and morphism hypotheses first.

\subsection{A comparison theorem for finite effect and sharp realizations}
Let an event system carry a fixed finite family of probability preparations. We distinguish the minimum dimension of an effect realization reproducing this family from the minimum dimension of a projection realization reproducing it. Both minima depend on the label constraints, not only the number of observed outcomes. The internally audited but unpublished result FRT011 of Higuchi \cite{FRT011}, the main theorem, Eqs.~(1.4)--(1.5), constructs for every $d\ge3$ and $q\ge2$ a finite PBA with a separating probability family having
\[
d_{\rm eff}=d,\qquad d_{\rm sh}=qd,
\qquad \Delta_{\rm val}=\Delta_{\rm sep}=\Delta_{\rm prob}=0.
\]
For $d=3m$ and every $k\ge1$ a connected finite PBA construction gives
\[
d_{\rm eff}=d,\quad d_{\rm sh}=qd,\quad
\Delta_{\rm val}=k,\qquad
k\le\Delta_{\rm sep}\le\Delta_{\rm prob}\le40k.
\]
The effect model is required to preserve $0,1$, complement, and every prescribed local disjoint sum, to be injective on labels, and to reproduce the listed preparation probabilities by density states. It need not reflect ambient order, compatibility or sum domain, or preserve multiplication; in particular it is not a sharp PBA embedding. The sharp model adds the projection requirement. Deletion retains all labels, constants and complementation, as well as the remaining contexts; isolated labels still carry their four-element complement blocks. On every retained label the probability-preserving deletion test requires a convex combination of valuations of the remaining diagram. Here the deficits distinguish deleting enough contexts to obtain one deterministic valuation, deleting to separate events, and deleting to reproduce the fixed probability family classically. They are not contextual fraction. The construction includes a chain of finite KS seeds linked through prescribed shared anchors, and a refinement mechanism forcing sharp dimension multiplication. Each minimum-effect model has genuinely nonsharp effects. For fixed $d$ the finite list of preparations can be selected independently of $k,q$; this is not a claim of arbitrarily large $d$ with one unchanged finite list of preparations. The complete proof and exact reproducibility report accompany this manuscript as supplementary material, approved by the author for public distribution under CC BY 4.0 (\texttt{proof-FRT011-companion.tex} and \texttt{anc/check\_peres\_chain.py}). The result combines several costs independently with its explicit restrictions; it does not classify all finite PBAs or settle a general Hilbert representation problem. Its significance for this survey is that scalar, effect, sharp and deterministic separability tests are inequivalent even in sharply controlled finite families.

\section{Equational and conditional logic}
In a total Boolean algebra, term identities can be normalized into disjunctive form. In a PBA, such normal forms are valid within a known jointly compatible context, but their use across different contexts can manufacture undefined expressions. Proposition $\bigl((a\wedge b)\vee(a\wedge c)\bigr)=a\wedge(b\vee c)$ is a Boolean identity on jointly compatible triples. For the actual partial algebra one must either assert the context premise or treat definedness explicitly at each subterm. A partial equational consequence may require domain implications in addition to equality.

The free compatibility presentation in \cite{PBA-AB} is a useful reference for a many-judgment calculus rather than a total equational theory. For finite diagrams, a Boolean completion via classical propositional equations detects precisely the equalities visible to global Boolean-valued morphisms. It may collapse more than the universal PBA. Thus proving an equation in every total Boolean target does not prove it in a general free PBA. This is why a global classical SAT encoding, though useful to test characters, is not an exact evaluator for arbitrary PBA equations.

A computationally meaningful implication may have the form
\[
D(t_1)\land\cdots\land D(t_m)\land
\bigwedge_i(s_i=u_i) \ \Longrightarrow\ D(t)\land s=u,
\]
where $D$ is meaningfulness and each stated $s_i,u_i$ is assumed defined. The target model class must be specified. Real projections of a fixed finite dimension give polynomial equations and inequalities over matrix entries; all PBAs use the structural rules. Complexity and decidability results below apply to different choices of satisfiability, semantic validity and representation in this signature.

\section{Finite classification and atom graphs}
In a finite exclusive PBA, the atoms and their relation of compatibility encode substantial structure. The atom-graph results of Liu, Wang, Wang, Yan and Zhou \cite[Thms.~1--2]{PBA-AtomGraph} provide reconstruction under atomic completeness hypotheses. A context is represented by a maximal clique of pairwise comparable-as-compatible distinct atoms; these atoms are orthogonal, since two distinct atoms of a Boolean block cannot have a common nonzero lower bound. Equal joins of atom families are recognized by complementary cliques giving the same Boolean decomposition. One reconstructs labels by equivalence classes of admissible atom subsets rather than treating every subset of the vertex set as a new event. The same equivalence relation is used to show that normalized atom weights extend to consistent PBA states.

Two qualifications are essential. First, the graph attached to a selected set of projectors need not contain all atoms of the generated PBA; its reconstruction is not a theorem about that arbitrary selected graph. Second, finite Hilbert dimension is not finite cardinality of the full projection PBA. For instance the one-dimensional subspaces of $\mathbb R^3$ constitute an infinite family. If one restricts to finite PBA tables, exact enumeration must verify both orthogonality compatibility closure and all event identifications, not just graph conditions.

The finite-state contextuality hierarchy of Liu and co-authors \cite{PBA-Liu} is formulated for exclusive partial Boolean structures. Their finite-dimensional quantum statement connects KS contextuality and state-independent strong contextuality under its stated event algebra and quantum-state definitions. It does not identify the nonexistence of an arbitrary character with failure of any one finite probabilistic model to admit a classical extension. At the level of a finite labelled table, the set of state vectors and the convex hull of characters are distinct feasible sets.

\subsection{Minimal obstruction sizes and certification}
Cabello, Estebaranz and García-Alcaine give the eighteen-vector parity KS configuration \cite{PBA-KS18}. Xu, Chen and Gühne \cite{PBA-PeresConj} give the eighteen-vector minimality theorem for KS vector sets. Their Appendix D uses overlap constraints of complete contexts and a combinatorial elimination of smaller vector families. By contrast Peres \cite{PBA-PeresGeneral} gives a contradiction with nine projection operators via parity of joint spectra, including higher-rank operators. Consequently nine and eighteen count different objects and are not contradictory lower bounds.

The SIC thirteen-ray lower bound of Cabello, Kleinmann and Portillo \cite[Thm.~1]{PBA-Cabello13} uses fractional chromatic number and faithful orthogonal dimension: for every graph on at most twelve vertices their bound prevents $\chi_f>\Xi$, necessary for the stated SIC ray realization. The proof reduces disconnected cases and graph joins, enumerates remaining candidates and rules them out geometrically. Earlier work \cite{PBA-CabelloMixed} related ordinary chromatic number to necessary SIC conditions and explicit multipartite game constructions. The later weight and fractional chromatic criteria are more precise; ordinary chromatic number alone is not substituted for the necessary-and-sufficient weighted projector criterion in \cite{PBA-SIC}.

Waegell and Aravind \cite{PBA-Waegell} obtain bounded-size rank-varying critical KS sets across dimensions, e.g. at most nine contexts and thirty projectors in even dimensions at least ten. This is an upper bound for context complexity, not minimal rank-one cardinality nor a finite PBA table-size bound. Pavičić, Merlet, McKay and Megill \cite{PBA-KSVectors} separate incidence generation, rejection of all 0/1 assignments, and vector realization via exact/interval algebraic computations. The stages have different correctness and completeness contracts. Li and co-authors \cite[Secs.~7--8.2]{PBA-LiSAT} use certified isomorph-rejection with recursive canonical labels and SAT+NAUTY; after fixing a particular twenty-five-ray complete SIC configuration, forty-four combinatorial candidates of order thirty-three reduce to one orthogonally representable family, the Schütte set. This is a restricted enumeration and not a proof of unrestricted minimality in dimension three. A finite certificate must reproduce the exact search domain and identify which non-realizability checks were validated. Neither finite census is asserted to classify every PBA.

\section{Finiteness, completion and compactness}
There are at least four relevant notions of finiteness: finite label table, finitely generated PBA, finite presentation, and realization on a finite-dimensional Hilbert space. Bell's compactness argument concerns a finitely generated obstruction; it is not a finite-model property for partial equational logic. A finite diagram may generate infinitely many terms, even if the constitutive contexts are finite Boolean algebras. The finite-dimensional model $\operatorname{Proj}(\mathbb C^n)$ is an infinite PBA unless $n$ is very small. A finite-dimensional vector representation is a finite algebraic witness for an input presentation, not a finite host PBA.

Van den Berg and Heunen \cite[Thm.~7]{PBA-VH} extend the context colimit result to partial complete Boolean algebras, with corresponding preservation of complete compatible operations. This is a different signature: a context may have arbitrary joins, and a morphism may be required to preserve them. Thus finite context reconstruction of the finitary PBA is not automatically normal or complete. Harding and Heunen's short-context approach \cite[Thms.~3.3,3.7,3.12]{PBA-HShort} retains through small Boolean subalgebras information needed to reconstruct the orthomodular object and relevant states under their hypotheses, but normality criteria for infinite operator structures are not recovered from finite contexts alone. A proposed completion preserving finitary compatibility and all new infinite joins should specify what must be reflected and whether the existing labels and contexts retain their relations.

For a finite context cover with finitely many atoms per context, classical-value feasibility is a finite constraint satisfaction question. For arbitrary PBA $A$, compactness of $\{0,1\}^{A}$ gives a different theorem: if every finite subsystem of all character constraints admits an assignment, the entire system does. The constraints are clopen, determined by finitely many coordinates. Thus any obstruction to a character has a finite inconsistent subset. This observation is equivalent to the propositional finite witness argument, but does not provide a bound on the number of generated events or on the number of constraints needed as a function of generators. The existence of a compact product of scalar coordinates says nothing about compactness of the class of finite-dimensional quantum realizations.

\section{Decidability, complexity and exact constraint models}
Dawar and Shah \cite{PBA-DawarShah} distinguish meaningful satisfiability in all nontrivial PBAs from meaningful satisfiability in Hilbert projection PBAs. In their terminology the general satisfiability problem is NP-complete (Thm.~4.5), fixed real dimension $d\ge3$ gives existential theory of the reals completeness in the specified weak/nonzero and strong/unit forms (Thm.~6.9), and complex dimension $d\ge4$ gives $\exists\mathbb R$-completeness for the strong/unit form $\mathrm{SAT}_{=1}$ only (Thm.~6.16). Their reductions use KS gadgets to enforce nontrivial projective relations, then translate real geometric constraints. Theorem 7.4 proves undecidability for both the unbounded finite-dimensional and unrestricted Hilbert projection classes, over either real or complex scalars. The finite-dimensional class version is additionally recursively enumerable complete by the proof and Props.~6.3, 6.11; this is not a statement of r.e.-completeness for the unrestricted Hilbert class. Theorem 7.7 treats quantum homomorphism consequences.

For a fixed explicit finite chart, an entrywise polynomial encoding is instructive. To each event assign a real symmetric or complex Hermitian $d\times d$ matrix $P_a$. Impose
\[
P_a^2=P_a,\quad P_{a'}=I-P_a,\quad
P_0=0,\quad P_1=I,\quad
P_aP_b=P_bP_a,\quad P_{a\wedge b}=P_aP_b
\]
on all required pairs, together with desired distinctness, commutator nonvanishing or exact order-reflection inequalities. Over the complex field write each matrix entry in real and imaginary parts. For instance distinctness is a positive squared Frobenius distance; failure of compatibility is a positive squared commutator norm. Thus existential semialgebraic feasibility gives a decision procedure in fixed finite dimension for a fully specified finite diagram. This upper bound does not imply an arbitrary additional reflection condition remains complete for the same complexity class; hardness needs its own reduction. Quantifier elimination also provides no uniform finite dimension at which to stop searching for an unbounded-dimensional model.

Fritz \cite[Lem.~10]{PBA-FritzUndec} constructs a hypergraph whose projection representations correspond to quantum solutions of a binary linear system. Each variable contributes projectors labelled by its two outcomes; each relation contributes one event for every satisfying parity assignment, and contexts impose complete orthogonal resolutions and agreement of marginals. This connects finite projection relations to group word phenomena. Slofstra's embedding theorem \cite[Thm.~3.1]{PBA-SlofstraGroups} preserves a designated central involution inside solution groups, supplying a way to transfer hardness rather than merely translating notation. The ensuing undecidability is about the existence of representations satisfying those relations. It does not settle a decision problem requiring a faithful map of an arbitrary complete PBA table unless the faithful-table reduction is supplied.

A free hypergraph C*-algebra is generated by projectors $P_v$ with $\sum_{v\in e}P_v=I$ for each complete context. Fritz \cite[Thms.~2.3,2.16,3.1,3.4,3.6]{PBA-FritzHyper} shows that such algebras arise as finite colimits of finite-dimensional commutative C*-algebras; nonzero abstract star algebra need not yield a nonzero C* completion; residual finite-dimensionality and tracial existence have undecidability phenomena. The point of this distinction is positivity: a formal quotient by equations can have an algebraic model and nevertheless fail operator norm positivity. A PBA colimit may also preserve partial terms without a faithful C* representation.

Finite density and approximate representations are still different. Slofstra \cite[Thm.~1.1, Cor.~1.4]{PBA-SlofstraClosure} constructs a game with perfect approximate finite-dimensional correlations but no perfect spatial strategy, and establishes undecidability for existence of a finite perfect linear-system strategy. Thus one cannot convert a convergent sequence of finite success probabilities into a certificate that a prescribed exact projection relation has a spatial realization. The implications depend on the correlation model: exact finite-dimensional, closure of finite-dimensional, spatial, commuting. A probability state on a PBA is much weaker than a commuting-operator representation of a correlation game.

\begin{table}[htbp]\centering\small
\caption{Computational regimes. Scope is part of each theorem.}
\begin{tabular}{p{.30\linewidth}p{.32\linewidth}p{.29\linewidth}}\hline
Question & Method/result & Not implied\\\hline
Finite character table & Boolean clauses/SAT & Nonclassical operator representation\\
Finite scalar states & Rational linear constraints & Sharp realization\\
Fixed $d$ projection feasibility & Real algebraic constraints; existential-real hardness in stated cases & Uniform dimension bound\\
Unbounded operator feasibility & Solution-group reduction; undecidable & Arbitrary faithful PBA tables without reduction\\
Exact vs approximate quantum game & Nonclosedness; limiting correlations & Exact finite or spatial realization\\\hline
\end{tabular}\end{table}

\section{Category theory, Stone-type constructions and duality}
The context colimit can be compared with Stone duality: each Boolean context $B$ has spectrum of homomorphisms $B\to2$, and restriction along inclusions gives the opposite diagram. Its inverse limit consists of compatible choices of characters on all contexts, hence precisely the characters of the PBA. This uses the usual classical Boolean prime ideal framework. In the KS case, the limit has no points, which poses a no-go question about any ordinary functorial spectrum that agrees with Stone's on Boolean objects.

Van den Berg and Heunen \cite[Thms.~6--9]{PBA-Localic} prove that a contravariant locale-valued functor extending the ordinary Stone spectrum of Boolean algebras is trivial on the projection PBA of $M_n(\mathbb C)$ for $n\ge3$. The proof uses closure of compact regular and coherent locales under the relevant limits; the limit of the Boolean-context spectra is trivial, and the functorial cone factors through it. Reyes \cite[Thms.~1.1--1.2,5.6]{PBA-ReyesSpec} proves corresponding obstructions for ordinary prime/maximal spectra of rings/C*-algebras. These theorems do not forbid a functor taking values in a different category, a noncommutative spectrum with nonordinary components, or a context-indexed topos.

The integer-matrix result of Ben-Zvi, Ma and Reyes \cite[Thm.~3.10, Cor.~3.11]{PBA-BMReyes} removes dependence on geometric angles: no KS coloring exists on the partial Boolean algebra of idempotents in $M_3(\mathbb Z)$. Their proof constructs explicitly incompatible finite coloring constraints, eliminates cases using orthogonal idempotent products, and uses permutation conjugation to reduce the remaining assignments. For every unital ring and $n\ge3$, the induced matrix-ring morphism transfers the obstruction, yielding an empty partial prime spectrum and trivial commutative-ring context colimit. Idempotents need not be self-adjoint projections: this is a distinct algebraic generalization, not a Hilbert realization theorem.

A subtler alternative to a trivial ordinary spectrum is Bohrification. Caspers and co-authors \cite{PBA-Caspers} describe the internal locale for matrix algebras using a context-indexed Heyting frame. Heunen, Landsman and Spitters \cite[Thm.~23]{PBA-HLS} show correspondences among quasi-states, measures on projections, internal Boolean-lattice valuations and continuous valuations on the internal Gelfand spectrum of a Rickart C*-algebra. The frame is generated by ideals in a context-indexed Boolean structure, and a measure extends by taking suprema over its generating lattice. Spitters \cite[Thms.~7,9]{PBA-Spitters} interprets external locale points as consistent ideals of partial measurement outcomes and a sheafified locale as classifying maximal-context outcomes. A selected maximal-context outcome is not a global assignment to all contexts. Domenech, Freytes and de Ronde \cite[Thms.~3.4,5.5]{PBA-Domenech} express the KS obstruction by absence of a spectral-sheaf global section and study compatible actualization of modal possibilities. These constructions give context-indexed representations that evade, rather than contradict, ordinary-spectrum obstructions.

Harding and Navara \cite[Thm.~2.7]{PBA-HardingNavara} and Harding, Heunen, Lindenhovius and Navara \cite{PBA-HHLN} reconstruct OML and OA structures from posets of Boolean subalgebras, with caveats on degenerate/small cases and morphism conditions. Their directions construction tracks the two ways of distinguishing a nontrivial Boolean complement pair across local inclusions. This demonstrates that there is structure other than a global Stone spectrum. One must not collapse all approaches into a statement that the graph of contexts is an ordinary dual space.

\section{Interfaces with OML, orthoalgebras, effect and operator algebras}
The following map distinguishes inclusions of structures from forgetful constructions:
\[
\begin{array}{ccc}
\text{OML} &\longrightarrow& \text{exclusive PBA}\\
\downarrow&& \downarrow\ {\text{orthosums on compatible disjoint pairs}}\\
\text{OMP} &\longrightarrow& \text{orthoalgebra}\ \longrightarrow\ \text{effect algebra}\\
&&\\[-1ex]
\operatorname{Proj}(M_n) &\lhook\joinrel\longrightarrow&
[0,I]_{M_n(\mathbb C)_{\rm sa}}.
\end{array}
\]
Under the strong PBA convention, the transitive (LEP) objects are the OMPs with their compatible Boolean pieces, as noted after Proposition 22 of \cite{PBA-AB}; the correspondence reads a PBA as a bounded orthocomplemented poset with sums on exclusive events, and reads an OMP as a PBA only with the stipulated pairwise-compatible-set/common-Boolean-context axiom. The morphisms on the PBA side preserve compatible pairs, relative Boolean operations and complement; on the OMP side one must take the corresponding maps preserving those Boolean contexts (not every arbitrary order-preserving map). An OMP convention not imposing the common-context property does not give this identification without further proof. The top arrow forgets noncompatible lattice operations. In an OML the commutation relation supplies a PBA, and the induced sum on orthogonal elements is a partial operation. For an exclusive PBA, if $a\perp b$ and $(a\oplus b)\perp c$, transitivity of the order yields $a\le c'$ and $b\le c'$, so $a,b,c$ are pairwise compatible and the two associativity expressions agree in their common context. This proves the partial associativity of its orthosum; complements and the self-orthogonality axiom follow from Boolean arithmetic. Conversely not every OA admits the jointly Boolean clique property under an arbitrary compatibility relation. In the lower arrow from specific projection effects, the interval has many unsharp elements, and $\oplus$ has wider meaning through sums of positive matrices bounded by the unit.

Gudder \cite[Thm.~5.4]{PBA-Gudder} gives partial-residuated-map coordinatization of OMP intervals, distinct from total lattice terms; Chovanec \cite[Thm.~3.6]{PBA-Chovanec} analyzes common Boolean refinements under c-f-distributivity; Brabec \cite[Thms.~2--3]{PBA-Brabec} distinguishes compatibility-maximal blocks and their Boolean and complete structure under the stated OMP assumptions. These are not interchangeable definitions of a PBA. On the other hand, the relation-algebra and ordinary-language distinction in Bell's proof of reflection persists across these signatures: an extension of probability data need not preserve the original partial Boolean operations or their domains.

An OMP strong embedding problem concerns injectivity and order reflection of every event, and preservation of all defined orthogonal sums. A PBA induced embedding question adds a different compatibility-reflection relation when that is part of the source data. The weak Hilbert embedding project of Higuchi \cite{H8}, Thms.~18.1 and 19.1, uses a finite tree and exact one-cycle operator-interface criterion. Matching boundary chart transports at the same endpoint is a genuine prerequisite. There is no automatic transfer to arbitrary PBA tensors; an induced PBA embedding additionally preserves all original Boolean contexts and reflects disallowed compatible pairs if required. This is why an answer to a weak projection-hypergraph satisfiability problem is not by itself a complete embedding classification.

\section{States on partial Boolean algebras}\label{sec:states}
A state $\nu:A\to[0,1]$ restricts to a finitely additive normalized probability measure on each Boolean context. Equivalently, $\nu(0)=0$, $\nu(a')=1-\nu(a)$, and
\[
\nu(a\vee b)+\nu(a\wedge b)=\nu(a)+\nu(b)
\]
for all compatible pairs. This observation is formalized in \cite[Prop.~7, Lem.~8]{PBA-AB}. States of a finite PBA are a bounded rational polyhedron: all constraints are linear with integer coefficients. Some systems have no states; some have states but no characters; still others have separating probability states without separating characters. A PBA morphism pulls back any state, but extension to a larger PBA need not exist. Even where every old character extends to a free compatibility enlargement, nonclassical states are not automatically extended.

On a finite atom-based exclusive PBA, states can instead be specified by atom probabilities with every maximal clique's values summing to one, under the reconstruction hypotheses of \cite{PBA-AtomGraph}. The proof is stronger than mere consistency of selected measurement marginals: equality of joins has been identified through complementary cliques. For an unconstrained hypergraph, one can impose only the normalization on each edge without proving the corresponding weights define a state on the full generated PBA.

Contrast finite additive states with actual operator density states. Döring \cite{PBA-Doring} extends KS to von Neumann algebras lacking the stated type-$I_1,I_2$ summands by using results on projection measures and a noncombinatorial proof for factors. Positive linear states may remain even though the algebraic characters do not. An internal locale-valued probability correspondence is possible under Rickart hypotheses \cite{PBA-HLS}; not every arbitrary PBA probability function must arise from a density matrix. The conditions for actual operator-state realizability should include representation, normality where relevant, and the preservation of all context labels.

A useful comparison is quantum-effect probability data in the independently audited FRT011 result. There the preparations and their exact values are fixed and separating; dimension lower bounds concern models reproducing these values, not all states on the abstract event algebra. To infer a state-realization theorem from a finite list of experiments one would have to show that the list is sufficient to determine every algebraic state or delimit the desired state subset, which is not asserted.

\section{Probability: local marginals, global models and contextuality}
For a finite PBA let $S(A)$ denote its state polytope, and $C(A)$ the convex hull of all characters if any exist. A state is classically extendable to $B(A)$ exactly if it lies in $C(A)$. Indeed, a finite PBA has finite Boolean approximation because the latter is generated by finitely many labels. Every normalized measure on it is a convex combination of its atom characters; conversely each character has a unique extension to that Boolean algebra and mixtures extend by linearity. This shows that consistency of all local marginals is not sufficient for a classical state. If characters are enumerated as $v_j$, the criterion becomes feasibility of
\[
\sum_j w_jv_j=\nu,\qquad w_j\ge0,\qquad \sum_jw_j=1.
\]
A rational separating hyperplane certifies failure for a rational state. If there are no characters, every probability state fails this classical extension criterion.

Abramsky and Brandenburger \cite[Thm.~8.1]{PBA-AbrBra} treat finite empirical scenarios using a distribution presheaf: a context has a distribution on assignments, locally consistent when restrictions agree on intersections. A factorizable hidden-variable model exists iff a global distribution section induces the marginals. The forward direction extends each hidden-variable response by a product across all measurement labels and sums the products over hidden variables; the reverse direction uses deterministic response functions indexed by global assignments. Thus their global-section theorem solves the equivalence between these two notions. For a PBA with extra prescribed event relations, global assignments must respect those too. One must not replace its classical-character problem by the unconstrained joint-distribution problem.

\subsection{Acyclic gluing, cycles and finite separation}
Atserias and Kolaitis \cite[Thms.~4--5]{PBA-AK} characterize universal local-to-global consistency of relations over positive semirings through acyclicity, join trees, running intersection, Graham reduction, and chordal conformality. Their result includes Vorob'ev's classical-probability theorem. Here is a useful PBA specialization with actual Boolean labels.

\begin{proposition}[Join-tree gluing]
Let a finite PBA be covered by finite Boolean subalgebras indexed by a tree, so that the nodes containing any fixed event form a connected subtree. Suppose each required partial operation appears in some node. Every state is a convex combination of characters.
\end{proposition}
\begin{proof}
For two adjacent contexts $B,C$ with overlap subalgebra $D$, the state gives normalized atom weights $\nu_B,\nu_C,\nu_D$. Every atom in either block has a unique parent atom in $D$. For atoms $b,c$ with common parent $d$ define joint weight $\nu_B(b)\nu_C(c)/\nu_D(d)$ if the denominator is positive, and zero otherwise; weight zero for different parents. A zero denominator forces all relevant numerator weights zero. Summing over the other coordinate gives the original atom marginals. For a whole tree, inductively attach leaves, applying the same formula to the existing joint distribution of compatible choices and the new block. Running intersection makes all previously shared labels appear in the attaching edge. Thus every resulting family of atom choices agrees on common labels, defines a character because all operations appear in contexts, and preserves each marginal. The finite mixture is the desired state.
\end{proof}
This is an exact labelled-diagram adaptation of join-tree consistency, not the converse of the general hypergraph theorem. Nonacyclic incidence need not produce a contextual state for every constrained PBA; extra Boolean relations can remove possible inconsistent distributions.

In the binary $n$-cycle, Araújo et al.\ \cite[Thms.~1--2]{PBA-NCycle} give the exact noncontextual polytope by positivity and all cycle inequalities with odd number of minus signs:
\[
\sum_{i=0}^{n-1}\gamma_i\langle X_iX_{i+1}\rangle\le n-2,
\qquad \gamma_i\in\{-1,1\},\quad\prod_i\gamma_i=-1.
\]
For a deterministic global assignment $\prod_iX_iX_{i+1}=1$, so at least one of the signed products is negative; averaging proves necessity. Their sufficiency/facet argument eliminates variables through an added chord, combining a shorter cycle with a triangle. Thus rediscovering cycle inequalities does not establish a new obstruction theory. Xu and Cabello \cite{PBA-XuCompat} prove that, for finite ideal-measurement compatibility graphs, some contextual quantum realization exists precisely when there is an induced cycle of length at least four. The necessity uses chordal perfect elimination and gluing; sufficiency realizes a contextual induced cycle and extends the graph. It is an existence theorem over realizations, not a characterization for every fixed state or for arbitrary Boolean diagrams with additional identities.

\subsection{Three quantitative perspectives}
The contextual fraction of Abramsky, Barbosa and Mansfield \cite[Thm.~1]{PBA-CF} is the complement of the largest subprobability weight attributable to deterministic global assignments. It is computed by a linear programme: maximize $\mathbf1^Tw$ subject to $Mw\le p$, $w\ge0$, where the incidence matrix $M$ sends global assignments to context-outcome marginals. The dual minimization over weighted inequalities certifies the optimum. This differs from the deletion count of contexts in FRT011. A context deletion changes the label diagram or its constraints; the contextual fraction changes a convex decomposition while keeping the scenario.

For finite exclusivity graphs, Cabello, Severini and Winter \cite{PBA-CSW} bound classical, quantum and larger probability models through the independence number, Lovász theta and fractional packing number in the graph setting. Acín, Fritz, Leverrier and Sainz \cite{PBA-AFLS} refine this using hypergraph normalization. Their Thm.~2.5.3 shows every extreme probabilistic model is the zero-extension of a unique model on an induced subscenario: because all facets of the polyhedron are obtained by imposing some vertex weight zero, descend through such facets until the feasible set is a singleton. Their Thm.~7.4.3 gives $Q_1\subsetneq CE^\infty$ for a concrete family derived from Johnson schemes, using a graph Shannon-capacity gap. Thus enforcing consistent exclusivity on all powers does not characterize even that semidefinite first level in general. One must state which of the graph, hypergraph and PBA signatures is being optimized.

Fritz and co-authors \cite{PBA-FritzLO} introduce local orthogonality constraints for multipartite correlations. Such constraints may strengthen no-signalling tests under repeated compositions; they are not equivalent to requiring a common Boolean subalgebra for every pairwise compatible set of arbitrary PBA events. Likewise Horodecki et al.\ \cite[Thm.~1]{PBA-Horodecki} study continuity of a relative-entropy resource distance through optimization over contextual probability models. The scalar LP, graph-theoretic SDP, repeated exclusivity and entropy approach give different feasible regions.

Raeisi, Kurzyński and Kaszlikowski \cite[Eq.~19]{PBA-Entropy} derive an entropic inequality from the product constraint on the six Peres--Mermin triple observables. In the raw deterministic quantum parity pattern all six triple products have zero entropy. Mixing with an all-positive classical parity pattern leads to a maximal entropic violation in their scheme. It illustrates that entropy, parity and the contextual fraction need not detect the same representation of probability data.

\subsection{Cohomological obstructions}
The sheaf construction yields an obstruction via Čech cohomology of a presheaf of modules built from allowed local sections \cite[Props.~4.2--4.3]{PBA-CohOriginal}. A genuine global section extends its local restriction and therefore makes the associated obstruction vanish. The converse can fail: compatible families in the free module may be formal sums with cancellation and need not select any actual assignment. Carù \cite[Prop.~3.1, Thm.~3.2 and Sec.~4]{PBA-Caru} explicitly explores incompleteness of the obstruction and gives counterexamples to proposed completeness under extra conditions. Abramsky et al.\ \cite[Thm.~21]{PBA-CohParadox} show implication relations between affine all-versus-nothing arguments, cohomological strong contextuality and ordinary strong contextuality. Their stabilizer analysis identifies a class with particularly simple parity certificates. It is not an unconditional completeness theorem for PBA cohomology. An improved obstruction should therefore demonstrate an actual gain in completeness for a stated class, not simply replace the same set of constraints by a cocycle notation.

\section{Measurement: sharp, unsharp, operational and precision}
The two-outcome projective observable $(p,I-p)$ is a Boolean context. Pairwise commuting sharp observables admit a joint projective measurement; their joint outcome projections are the products of the chosen outcome projections. This follows from simultaneous commutativity and the normalization of each resolution of identity. General POVMs have positive operators $E_i$ with sum $I$ but $E_i^2=E_i$ is not required. Their joint measurability means existence of a positive operator distribution with specified marginals. Pairwise joint measurability need not imply joint measurability of a whole family.

This distinction is quantified by Kunjwal, Heunen and Fritz \cite{PBA-KunjwalGraph}: a finite downward-closed compatibility hypergraph can be realized by binary POVMs using Clifford generators for each minimal incompatible subset, then direct sums. For mutually anticommuting Hermitian symmetry generators $\Gamma_i$, the effects $(I\pm\eta\Gamma_i)/2$ admit joint measurements for specified subsets for appropriate $\eta$. Their threshold construction realizes all maximal proper subsets of one minimal incompatible set while the entire set is incompatible. Direct sum over such obstructions realizes the full hypergraph. In a PBA of sharp projections, by contrast, pairwise commutation is jointly meaningful. This supplies a rigorous reason not to identify arbitrary POVM measurement hypergraphs with PBA compatibility graphs.

Andrejic and Kunjwal \cite[Thms.~7--8]{PBA-Andrejic} use marginal surgery and geometric criteria for qubit POVMs. They realize $N$-cycles, $N$-Specker scenarios and all four-vertex joint-measurability structures in qubit dimension. The general realization result of \cite{PBA-KunjwalGraph} allows dimension to increase; the claim that all such structures already occur for qubits remains conjectural in the cited work. Discriminating fixed-dimension and unrestricted dimension is therefore essential. Cabello's POVM contextuality constructions \cite{PBA-CabelloPOVM} and Spekkens' operational framework \cite{PBA-SpekkensOper} show why noncontextuality definitions must accommodate equivalences between measurement procedures and preparations. An operationally indistinguishable pair of effects is not automatically two identical labels of a stipulated PBA; conversely, operator equality need not determine every implementation property.

Finite precision gives another separation. Meyer \cite[Lems.~1--3]{PBA-Meyer} constructs a coloring of rational unit vectors on the sphere using parity, and demonstrates density of the selected vectors and rational orthogonal triads. Kent \cite[Lems.~1--4]{PBA-Kent} extends this kind of construction to suitable dense families of finite-dimensional sharp resolutions. They do not give a character of the full Hilbert PBA of dimension three or more. Simon, Brukner and Zeilinger \cite{PBA-Simon} instead label observables by operational switch positions and quantify the precision needed to rule out a common noncontextual assignment. If there are $N$ KS triad constraints, each satisfied with probability exceeding $1-\varepsilon$ by a putative common assignment, the union bound gives a probability exceeding $1-N\varepsilon$ that all hold. For $\varepsilon<1/N$ this contradicts the KS obstruction. The tension is between operational assumptions and the dense-subset algebraic model, not contradiction between the underlying mathematics.

Frembs \cite[Thms.~3--4]{PBA-Frembs1} formulates context connections: a classical embedding of the specified spin-one observables induces transports of atomic outcomes with trivial cycle holonomy. The proof starts from induced measurable partitions of a common classical space. The companion article \cite[Thm.~4]{PBA-Frembs2} relates faithful classical embedding of finitely generated observable algebras to separation through classical marginal state families under specified definitions. This is stronger than the existence of merely one noncontextual empirical state. It suggests a useful route for studying consistency of actual cyclic transports, but provides no unrestricted gluing theorem for prescribed noncommutative operator embeddings.

\section{Composition: universal tensors and operational joint models}
A categorical distinction is already visible for two classical bits. The ordinary product of Boolean algebras is a disjoint-alternative event algebra, while their Boolean coproduct represents independent joint possibilities. For PBAs the tensor proposed in \cite[Prop.~27]{PBA-AB} starts with the coproduct $A\oplus B$ and freely forces the pairs drawn one from each factor to be compatible. This is not by definition the Hilbert tensor. Any two binary valuations on factors extend uniquely to that tensor, since the common target $2$ has total compatibility. The subsequent LEP reflection of \cite[Thm.~26]{PBA-AB} still admits these extensions. Under separation of each factor by characters, the two inclusion maps remain injective, as can be seen by choosing an appropriate character on one factor and any character on the other. No conclusion follows about separation of arbitrary mixed terms.

In particular, projection PBAs of two qubits admit binary valuations individually and their abstract free tensor retains such valuations. The full four-dimensional Hilbert projection PBA does not. This supplies a concrete obstruction to the comparison being an isomorphism. Free compatibility by itself does not generate every entangled event and every relation among them. The universal construction captures a way to impose independently measurable factors but not an automatic completion of the full quantum composite.

In the OA category Foulis and Pták \cite[Thms.~2.4,4.11]{PBA-FPtensor} give an exact tensor construction with one Boolean factor using refinements of Boolean partitions and OA-valued labels. This works in a different category with bimorphisms preserving appropriate sums. It does not establish arbitrary two-factor PBA equality to Hilbert tensor. Our PBA questions therefore distinguish free PBA tensor, LEP reflection and OA tensor, rather than assuming a single monoidal category.

The operational tensor of two finite empirical models combines independent distributions on pairs of contexts. Karvonen \cite[Thms.~4.1,4.5,4.7,4.8]{PBA-Karvonen} gives a resource-category formulation of stochastic nonadaptive simulation; global-section distributions are maps from the terminal scenario, noncontextual fraction is monotone, Graham reductions give morphisms, and a model can be cloned in this setting iff noncontextual. The proof of no-cloning considers a map into many independent copies and then uses the fact that source-measurement sets either force all measurements jointly measurable or yield a smaller cloning model; induction yields noncontextuality. This is a statement about empirical simulation, not a theorem about copying arbitrary PBA elements.

Abramsky and co-authors \cite[Thms.~20,22]{PBA-Comonad} extend the framework to adaptive simulation using a comonad of measurement protocols. The normal form theorem identifies typed free-operation terms with those simulations; the no-cloning theorem survives allowing noncontextual resources. Barbosa, Karvonen and Mansfield \cite[Thms.~44,46]{PBA-ClosingBell} characterize suitable convex-preserving maps of empirical polytopes by noncontextual models on an internal mapping scenario satisfying a predicate. This gives a linear feasibility test in the nonadaptive setup and an explicit closed-category structure for deterministic scenarios. It should not be read as a universal graph tensor representation theorem for PBAs. Duarte and Amaral \cite[Thms.~10,13,14]{PBA-Duarte} treat the analogous resource question for prepare-and-measure behavior with operational equivalences, allowing unsharp responses. Their preservation of noncontextuality and monotone measures is distinct from character extension.

\section{Quantum information and computation}
The graph-game setting illustrates contextual constraints as computational resources. In a quantum graph homomorphism $X\to_qY$, each input vertex of $X$ has a PVM indexed by output vertices of $Y$, and joint forbidden output pairs enforce projection products zero. Mańcińska and Roberson \cite[Thm.~2.1, Cor.~2.2, Thm.~3.2]{PBA-GraphHom} reduce a perfect strategy to projective measurements with a maximally entangled state and show monotonicity of the complementary Lovász theta parameter. Harris \cite[Thms.~4.5--4.6]{PBA-Harris} gives gadgets reducing arbitrary synchronous games to three-coloring games while preserving the relevant models of perfect strategies, using three-outcome resolutions to encode original relations. Exact operator feasibility remains a noncommutative constraint, not graph colorability by ordinary pointers. Brannan, Ganesan and Harris \cite[Thms.~1.7--1.8,5.12]{PBA-QuantumGraph} develop quantum-to-classical graph homomorphism games, including universal measurement algebra lifting and residual finite-dimensionality and an algebraic four-color bound. The latter is not an assertion that every graph has a physical four-color quantum strategy.

For Hadamard graphs Avis et al.\ \cite[Thm.~3.1]{PBA-Hadamard} produce an explicit perfect game strategy. Phase encoding of the input bitstrings and Fourier transforms on maximally entangled systems make the probability of equal outputs proportional to the square of the signed sum of their bitwise differences. This is zero for adjacent inputs and one for identical inputs, as required. It demonstrates how local projective constraints can implement a task impossible under the corresponding classical color bound, under the game's assumptions. Hardy's construction \cite{PBA-Hardy} supplies a different kind of probability paradox; Sohbi et al.\ \cite{PBA-Sohbi} extend Hardy-like contextuality to higher-dimensional qudits using explicit compatibility graphs, states and inequalities with dimension-independent violation in their chosen families. They do not show that any noncolourable PBA gives unbounded computational speedup.

For measurement-based quantum computation, Raussendorf \cite[Thm.~2]{PBA-Raussendorf} establishes strong contextuality for deterministic $l_2$-MBQC evaluating a nonlinear Boolean function. If a supported global assignment existed, each binary measurement with binary setting would be an affine response in the setting. Together with the permitted linear feedforward, solving the causal system would yield an affine output, contradiction. The contextual fraction inequality of \cite[Thm.~3]{PBA-CF} refines this to a quantitative bound: average failure probability is at least the noncontextual fraction times the normalized Hamming distance of the target function from the allowed linear functions. These premises include the resource model and restricted classical control; such results are not an unconditional complexity-class separation.

Howard et al.\ \cite{PBA-Magic} establish contextuality as a resource in a specified odd-prime-dimensional stabilizer setting, connecting a graph independence computation to the relevant simulable polytope. Howard, Brennan and Vala \cite[Tables~2--4 and Eq.~45]{PBA-Stabilizer} compare graph invariants and explicit probabilities of separable versus entangled stabilizer orthogonality graphs. Negative quasiprobability connections \cite{PBA-SpekkensNeg} provide another formalism for resource obstructions; constraints on phase-space representation must be respected. Bermejo-Vega et al.\ \cite[Thm.~1]{PBA-BVG} show that universal qubit computation with state injection requires state-dependent contextuality for schemes with the specified positivity-preserving free measurements. This is not the statement that any contextuality is sufficient for universal quantum computation. Larsson \cite{PBA-Larsson} gives finite-precision/error-sensitive contextuality bounds, also emphasizing that a real noisy measurement's certified resource is an operational statement rather than a new partial-algebra identity.

These quantum-information applications give exact constraints and computable witnesses in stated settings. They do not eliminate the algebraic problems of constructing induced PBA embeddings, controlling new operations under extensions, or classifying faithful composite models. A general algebraic theorem useful for quantum information would have to preserve the measurement structures and transformations required by the intended protocol, rather than merely exhibit a finite graph with a contextual state.

\section{Three worked technical comparisons}
\subsection{Universal scalar interval and exact tests}
This subsection makes explicit an elementary ordered-vector-space calculation needed for the faithful effect-envelope question. It is included as a criterion derived by finite cone duality, not as a claim of priority for new mathematics.

Let $A$ be a finite exclusive PBA with at least one state. Form the real vector space $V$ generated by symbols $e_a$ for every $a\in A$, subject to $e_0=0$, $e_1=u$ and $e_{a\oplus b}=e_a+e_b$ on all existing orthogonal sums. The cone $C=\operatorname{cone}\{e_a:a\in A\}$ is polyhedral and closed. It has $0\le e_a\le u$ in its induced preorder because $e_a+e_{a'}=u$. Each vector is a finite real linear combination of event symbols and hence is bounded above and below by some real multiple of $u$ in the cone preorder. If a positive linear functional on $V$ vanishes at $u$, it vanishes on all $e_a$ and therefore is zero. Let $W=V/(C\cap-C)$, with induced pointed cone $\overline C$ and distinguished order unit $\overline u$.

\begin{proposition}[Finite scalar-envelope tests]\label{prop:cone}
The following hold for the canonical map $\iota:A\to [0,\overline u]_W$.
\begin{enumerate}[label=(\alph*)]
\item Its point evaluations by normalized positive linear functionals on $W$ are precisely the states on $A$.
\item It is injective iff states separate every distinct pair of labels.
\item It reflects the order iff for each $a\not\le b$ in $A$ there is a state with $\nu(a)>\nu(b)$.
\item It reflects the orthosum domain iff for each undefined pair $(a,b)$ there is a state with $\nu(a)+\nu(b)>1$.
\end{enumerate}
\end{proposition}
\begin{proof}
By construction every state yields a well-defined linear functional on $V$ nonnegative on $C$ and sending $u$ to $1$. It vanishes on the lineality space and descends to $W$. Conversely every such functional gives a state: finite orthogonal sums on all Boolean charts and complement normalization determine all local additive measures. Thus we have (a).

The dual cone tests membership of the closed polyhedral cone: $w\in\overline C$ iff $\lambda(w)\ge0$ for every positive linear functional. Every nonzero positive functional can be uniquely rescaled to send $\overline u$ to $1$, since vanishing at the order unit forces it to be zero. In a pointed cone, $w=0$ iff all positive functionals vanish at $w$ (apply cone membership both to $w$ and $-w$). With (a), equality of two canonical event images is exactly equality of all state values, proving (b).

Order in the interval is characterized by $\iota(a)\le\iota(b)$ iff $\iota(b)-\iota(a)\in\overline C$. By duality this is equivalent to $\nu(a)\le\nu(b)$ for all states. Since an existing order is preserved by the original orthosum relation, reflection is equivalent to the existence of a separating inequality for every absent order, proving (c). Finally, $\iota(a)\oplus\iota(b)$ is defined exactly if $\overline u-\iota(a)-\iota(b)\in\overline C$. The same duality gives (d).
\end{proof}
Consequently, on a finite table the existence of each state witness in (b)--(d) is an explicit rational LP test. Maximize $\nu(a)-\nu(b)$ or $\nu(a)+\nu(b)-1$ under the state constraints and compare the exact optimum with zero. For point separation run both orientations. These are exact for this scalar envelope and do not solve the stronger sharp projection problem. In particular, requiring separation of all incomparable pairs by order-directed state inequalities is stronger than merely having separating states. An ordinary graph realization uses unit vectors and orthogonality and may have no relation to those inequalities.

A useful smallest test is a horizontal union of two four-element Boolean algebras. Its normalized scalar states assign independent $s(x),s(y)\in[0,1]$, their complements determined by normalization. Every distinct nonconstant event pair is separated, and for every incompatible pair one can choose independent values both equal to one to show the scalar sum is not necessarily defined. In contrast, for an event system in which every state satisfies $\nu(a)+\nu(b)\le1$ but no source orthosum $a\oplus b$ exists, the scalar envelope necessarily creates that sum. No clever alternative choice of the target cone can restore reflection while using the same universal state cone. This is a precise warning against calling state separation full PBA faithfulness.

The representation agenda must now be phrased narrowly: the scalar ordered-space criterion is solved by these finite linear tests, while a structural characterization of their success, and transfer to generalized operator effects, exact sharp compatibility reflection, or uniform bounds across generated infinite presentations, remain research targets. This distinction strengthens the earlier weak-Hilbert work rather than silently recasting it as an already decided LP question. Problem 4 in the final agenda concerns structure beyond the LP test.

\subsection{Worked contextuality certificate: a Peres--Mermin square}
Here is an exact finite context-pattern example showing why local equations can be jointly satisfied by operators and not by characters. Define the Pauli matrices
\[
X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
Y=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
On $\mathbb C^2\otimes\mathbb C^2$ consider the nine symmetries
\[
\begin{array}{ccc}
X\otimes I&I\otimes X&X\otimes X\\
I\otimes Z&Z\otimes I&Z\otimes Z\\
X\otimes Z&Z\otimes X&Y\otimes Y .
\end{array}
\]
Each row and each column is a jointly commuting triple. The products of the three rows are $I$: in the third row $(XZ)\otimes(ZX)=(-iY)\otimes(iY)=Y\otimes Y$. The products of the first two columns are also $I$. In the third column $(XZ)\otimes(XZ)=(-iY)\otimes(-iY)=-Y\otimes Y$, so the product is $-I$. For spectral projections $p^\pm=(I\pm S)/2$ of an observable $S$, a PBA character assigns exactly one of $p^\pm$ the value $1$, giving a sign for $S$. Since each commuting triple has a joint Boolean context, its assigned signs multiply to the sign of its product: the spectral decomposition of the triple product excludes every inconsistent joint sign assignment. Multiplying the six constraints counts each of the nine signs exactly twice, hence yields $1$ on the left and $-1$ on the right. This is impossible.

The operator model is explicit and the contradiction is independent of the density state. It uses functional relations in six local contexts and relates the same event across two contexts. It is not merely a graph non-3-colourability result and does not assert a minimum number of rank-one rays. The finite diagram of contexts can be considered as a presentation; if a character existed on the PBA it would restrict to this inconsistent set of equations. The argument recovers the parity mechanism in \cite{PBA-PeresGeneral} and explains the starting point for the entropic and resource-theoretic examples.

The parity certificate can be made into a linear constraint. Introduce bits $z_{ij}\in\mathbb F_2$ for the nine signs. The sum of the three row equations and three column equations cancels every variable, but the right-hand side is $1$. The contradiction is an explicit $\mathbb F_2$ linear combination of the equations. Not every KS contradiction is of this form: a general context enforces exactly one true atom, not merely odd parity, and complement and equality restrictions may require more than linear equations. Thus a parity proof is a readily verifiable sufficient certificate but is not a replacement for general SAT or PBA proof search.

\subsection{State-independent contextuality as weighted operator separation}
The noncolourability of all complete contexts is not the same as state-independent violation of a single inequality. One of the exact tools is Cabello, Kleinmann and Budroni's Theorem 3 \cite{PBA-SIC}. For a prescribed finite set $S=\{P_1,\ldots,P_n\}$ of rank-one projections and its orthogonality graph $\Gamma$, their necessary and sufficient condition for the stated SIC notion is existence of $w_i\ge0$, $0\le y<1$ with
\[
\sum_{i\in I}w_i\le y \quad(I\ \hbox{independent in }\Gamma),
\qquad
\sum_i w_i P_i\ \ge I_H .
\]
The second inequality is operator order, not simply trace, so the geometry of the realized projections matters.

Here is the sufficiency mechanism, keeping track of which model is being constrained. A deterministic assignment of binary outcomes $v_i$ is scored by
\[
F(v)=\sum_i w_i v_i-\sum_i\sum_{j\in N(i)} w_i v_i v_j .
\]
If two adjacent vertices have value one, their contributions to the first sum are offset at least once by the penalty. More precisely, write $S_1=\{i:v_i=1\}$. The contribution from $i\in S_1$ is $w_i(1-|N(i)\cap S_1|)$, so nonisolated vertices contribute at most zero. Isolated vertices in the induced subgraph on $S_1$ form an independent set, whose total weight is at most $y$. Thus $F(v)\le y$ for every deterministic assignment, whether or not it obeys orthogonality. The same bound holds by convexity for mixtures of assignments. In a quantum state $\rho$, orthogonal projectors have product zero. The corresponding score is
\[
F_\rho=\operatorname{Tr}\Bigl(\rho\sum_iw_iP_i\Bigr)\ge \operatorname{Tr}\rho=1>y .
\]
Hence all density states violate this particular inequality.

For necessity, the cited proof starts from a separating linear functional on expectation data of all jointly measurable contexts. Coefficients multiply the products of projections over cliques. Products of two or more distinct orthogonal rank-one projections vanish, so the quantum functional reduces to the one-projector weighted sum. It bounds all independent deterministic assignments; retaining only nonnegative singleton coefficients preserves the appropriate independent-set bound by considering the subset of vertices with nonnegative coefficients, while increasing the operator sum. Rescale the positive quantum separation threshold to one. This gives the stated condition. The step uses the specified SIC definition and compact convex separation of the relevant full sets of correlations; one cannot apply it without modification to unrelated unsharp POVMs or to a partial PBA with additional events not in the chosen graph.

An especially useful consequence is a graph-only obstruction obtained by taking the trace:
\[
\sum_i w_i\ge d,\qquad \max_{I\ {\rm independent}}\sum_{i\in I}w_i<1 .
\]
The dual linear programme for fractional chromatic number maximizes the total nonnegative vertex weights subject to each independent-set sum at most one. Rescaling by $y$ when $y>0$ gives $\chi_f(\Gamma)>d$; if $y=0$, singleton independent sets force all weights zero, contradicting the operator inequality. Thus ordinary chromatic number greater than $d$ is necessary but weaker than the fractional condition. The refined thirteen-ray theorem uses this sharper obstruction together with faithful orthogonal dimension.

The converse from fractional chromatic number alone fails. In the example of \cite[Thm.~1]{PBA-SIC}, append a universal orthogonality vertex to the thirteen-vertex Yu--Oh graph, yielding a graph representable in dimension four with fractional chromatic number above four. Any such realization contains a projection orthogonal to all original projections. In the pure state of this extra projection, all original outcomes have probability zero and the extra one has probability one, a classical assignment. Equivalently, the weight criterion cannot hold: on the extra ray the operator sum must act as at least one, so the extra weight is at least one, while its singleton independent-set bound is strictly less than one. This counterexample directly exposes why a graph-only numerical condition is insufficient for a prescribed realized set. It is a useful analogue of the failure of graph-only criteria for faithful PBA embedding.

For a fully specified family of rank-one projections, finding weights is a semidefinite feasibility problem once independent sets are enumerated; the strict margin can be tested by minimizing $y$ with the operator lower bound fixed. This characterizes a precise state-independent contextuality witness for that fixed family. The problem of finding a realization with such weights from an arbitrary graph includes the geometry and is not reduced to an LP or SDP in the weights alone.

\section{Research agenda: precise residual questions}\label{sec:open}
The preceding results give a map of what is already settled. We now propose testable research programmes that are not mere restatements of universality, scalar state feasibility or previously established graph theory. These are working research problems rather than claims that each question is an internationally recognized longstanding conjecture. Specific novelty requires continuing primary-source checks on any proposed solution.

\subsection{RP1: minimal cyclic labelled PBA obstructions}
\textbf{Input and quantifier.} All finite nondegenerate exclusive PBAs presented by one declared simple cycle of three-atom Boolean contexts, shared four-element Boolean interfaces, and arbitrary identified labels respecting their complements. Fix deletion as retention of labels and complements with surviving Boolean contexts (discard inadmissible non-PBA outcomes). \textbf{Goal.} Classify the inclusion-minimal diagrams with no valuation by a finite list of identity patterns or an explicit parametrized normal form together with a correctness theorem. \textbf{Boundary.} Unlabelled marginal acyclicity and cycle inequalities are already known; any candidate must verify all induced compatibilities and equality labels.
The join-tree theorem already resolves universal marginal consistency for arbitrary finite variable covers in the stated sense. A PBA can impose additional Boolean labels, quotients and forced compatibility, so the converse from unlabelled incidence does not give all minimal contextual PBA systems. Define admissible smaller diagrams by a specified context-deletion operation, including a precise rule about retaining old labels and reconstructing the partial algebra. Seek a normal form for single-cycle labelled systems with rank-three Boolean blocks and rank-two interfaces. The normal form must record accidental compatibilities and equalities, rather than classify only graph cycles. For such diagrams compute the exact state and character polytopes and determine which cyclic arrangements produce a genuine obstruction. A subsequent theorem should prove that leaf removal and context extension preserve the classification where the required running-intersection conditions hold. The existing exact cycle inequalities, hypergraph extremal-model theorem and chordal-graph characterization cannot be advertised as new solutions of this labelled problem.

\subsection{RP2: faithful one-relation enlargement}
\textbf{Input.} A finite PBA $A$, with nonempty nonseparating character family, and one unordered pair $R=\{(a,b)\}$. \textbf{Goal.} Decide whether the canonical morphism $\eta_R$ is injective for every such input by a terminating semantic or syntactic procedure, or prove undecidability for this exact input class. \textbf{Boundary.} If characters separate then $\eta_R$ is injective; all character extensions already exist; a semidecision of forced equality alone is not enough.
Let $A$ be a finite PBA with some but nonseparating characters. Consider the universal morphism $A\to A[\{(a,b)\}]$. Character extension is already established even when $A$ is not separated. Injectivity in the separating case has an elementary proof. In the remaining case, the concrete open obligation is an effective separation criterion for every pair of old labels under the single added compatibility condition. An equation forced by the term rules has a finite derivation; nonidentification needs a constructive countermodel or normalization. We propose searching for a bound depending on the finite old diagram and its nonseparating pairs. If such a bound cannot hold, a negative result must demonstrate unbounded proof/host growth or noncomputability for this exact class. Existing general operator satisfiability undecidability does not meet that requirement. A real advance would give either a terminating characterization or a rigorously delimited counterexample to any candidate characterization.

\subsection{RP3: mixed terms of free composites}
\textbf{Input and quantifier.} Every pair of finite PBAs with separating characters; form the stated free tensor and LEP reflection. \textbf{Goal.} Decide whether this reflected tensor is character-separated for all such pairs, or exhibit a concrete pair and distinct explicitly meaningful mixed terms that no product character separates, with a proof of their distinctness in the universal object. \textbf{Boundary.} Factor injection is already proved; a comparison with an operator tensor does not resolve the kernel of product character evaluation.
For finite PBAs $A,B$ with separating binary valuations, the factor maps into $X(A\otimes B)$, where $X$ denotes LEP reflection, are injective under the preceding argument. The open research target is whether and when characters separate every mixed term of this composite. Product characters are precisely the pairs of factor characters under universality. They cannot distinguish new terms that do not differ under Boolean completions. An exact mixed-term normal form must identify when this collapse is forced in the partial algebra itself, and when genuinely different terms agree at all product valuations. The required progress is a general normal form or a minimal family with a structural explanation, not a proof of factor injectivity already established. The known failure of equality with the full Hilbert tensor also concerns a different comparison.

\subsection{RP4: faithful effect envelopes}
\textbf{Input.} Finite exclusive PBA tables with the scalar-envelope LP criterion satisfied. \textbf{Goal.} Classify which admit a Hilbert projection or operator-system realization preserving and reflecting the declared partial relations; seek explicit uniform structural sufficient conditions with proofs or exact obstructions. \textbf{Boundary.} The finite scalar LP test is solved and must not be posed again as an open problem. The target operator extension has extra matrix-order and sharpness data.
Given a finite exclusive PBA with separating probability states, construct a universal ordered real vector space generated by its events modulo the orthogonal-sum relations, and let its cone be generated by event labels, possibly with specified additional closure. The interval from $0$ to the image of the unit defines an effect algebra if the order is proper. Proposition \ref{prop:cone} provides an elementary exact finite LP criterion for injectivity and reflection of order and orthosum domains in this canonical scalar envelope. The further research target is a structural characterization of PBA tables for which all these inequalities are witnessed, and a faithful sharp/effect operator extension beyond the scalar cone. This distinction avoids listing the solved LP criterion as an unsolved problem. A scalar interval alone has no designated PBA compatibility relation; an induced sharp embedding must separately preserve and reflect commutation. The independently audited dimension/cost results FRT011 demonstrate that minimum effect and projection dimensions can differ by arbitrarily large integer factors, but they do not prove an arbitrary faithful interval-envelope characterization. The related operator-interface results from \cite{H8} give fixed-diagram criteria, not an unconstrained completion theorem.

\subsection{RP5: quantitative classification beyond normalized state data}
\textbf{Input.} Fixed finite dimension $d$, and families of finite context-generating projection-PBA charts in that dimension (without assuming that the PBA they generate is finite), with original labels retained. \textbf{Goal.} Determine when the generated PBA remains finite and give sharp upper/lower size bounds by the number of generators or find unbounded examples for fixed generator count. \textbf{Boundary.} Unbounded-dimension undecidability and the independent label/dimension costs of FRT011 do not imply a uniform bound or a failure of one at fixed $(d,n)$.
Graph-only KS and SIC size classification is well developed in the restricted vector settings discussed above. A different problem concerns the minimal number of additional Boolean events generated by a finite set of measurement contexts while preserving a specified faithful embedding. If the graph is an actual atom graph of a finite exclusive PBA, use the reconstruction relation; otherwise additional atom identifications must be justified. A candidate general theorem can compare table-size growth, number of contexts, and dimension of faithful realization. Its proof must keep the input class fixed and avoid treating arbitrary supergraphs as witnesses. Likewise unbounded-dimension undecidability cannot be used as a contradiction to a fixed-dimensional real algebraic computation. A useful bridge would be a family of finite explicit PBA tables with independently verified dimension lower bounds and exact preservation requirements, not merely a family of graph game presentations. This is closely related to, but different from, the dimension and deletion-cost separation in FRT011.

\begin{table}[htbp]\centering\small
\caption{What a new theorem must add.}
\begin{tabular}{p{.27\linewidth}p{.32\linewidth}p{.31\linewidth}}\hline
Research target & Established boundary & Nontrivial proof goal\\\hline
Cyclic diagrams & Join tree, cycle inequalities, chordal ideal graph & Labelled Boolean-overlap normal form\\
Compatibility extension & Universal map, separating-character injection & Constructive pair separation with nonseparating characters\\
Free composite & Factor injection; Hilbert comparison fails & Mixed-term separation or structure of failure\\
Effect envelope & Exact finite LP criterion, controlled dimensions & Structural classification; faithful operator extension\\
Faithful finite representation & Graph realizability, fixed-$d$ decision & Generated labels and exact order/compatibility constraints\\\hline
\end{tabular}
\end{table}

\section{Conclusion}
The partial Boolean approach is a genuine algebraic foundation for local quantum events. The foundational obstruction concerns global characters, while its modern elaborations concern a spectrum of distinct models: separating values, normalized probabilities, graph and hypergraph constraints, exact and approximate operator realizations, induced maps, and resource simulations. Universal constructions determine which factorization properties exist; faithful preservation and separation determine whether those constructions are usable for a particular classification question. Theorems that resolve one model class are not silently transferred to a stronger class. This is especially important for attempted quantum composites, where abstract free compatibility, effect carriers and the Hilbert tensor retain distinct data.

The research value of the field lies precisely in these boundaries. Concrete progress would be a faithful-enlargement theorem with controlled proof obligations, a complete normal form for a nontrivial family of genuine cyclic Boolean-overlap diagrams, or a classification of canonical effect envelopes and their missing sharp constraints. Those would supply tools independent of selected numerical examples. The present survey does not claim their general solution.

\end{document}